\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\input{glyphtounicode}\pdfgentounicode=1
\usepackage[margin=1in,top=.75in,bottom=.75in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={The sharp height-six cutoff for P-partition uniqueness},pdfauthor={Robert Barritz},pdfsubject={Preprint, Version 1, 13 November 2026}}
\usepackage{aimr-frontmatter}
\newcommand{\PaperAssuranceStatus}[1]{%
  \par\noindent\textbf{Assurance status.} #1\par\medskip}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\sh}{\operatorname{sh}}
\PaperTitle{The sharp height-six cutoff for \(P\)-partition uniqueness}
\PaperAuthors{Robert Barritz}
\PaperPublicVersion{1}
\PaperEditionDate{13 November 2026}
\begin{document}
\PaperTitleBlock
\begin{abstract}
For naturally labeled posets of Greene shape \((6,2,2,1^k)\), the \(P\)-partition generating function distinguishes all orders up to isomorphism exactly when \(k\leq4\). At \(k=4\) we reduce the problem to seven-point marked cores and check all \(855{,}582{,}262\) isomorphism classes. Three exact finite evaluations separate the full census, including orders with a nontrivial ordinal split. At \(k=5\) we use an ordinal-sum lift of the published twelve-point collision. Adding common isolated elements gives the two ranges from these boundary cases.
\end{abstract}
\PaperAssuranceStatus{The cutoff is a candidate theorem, meaning that it is provisional. The complete exact computation was reproduced, with separate implementation checks of enumeration and evaluation. These checks share the written reduction to a finite census. The reduction and the arguments extending the boundary cases still lack a complete mechanical proof. No qualified human mathematical examination is documented.}

\section{Introduction}
For a finite naturally labeled poset \(P\), meaning that the labels increase along the order, write
\[
K_P(\mathbf{x})=\sum_{f:P\to\mathbb Z_{>0}\ {\rm weakly\ order\ preserving}}
                    \prod_{v\in P}x_{f(v)}.
\]
The Greene shape \(\sh(P)\) is the partition whose first \(j\) parts sum to the largest cardinality of a union of \(j\) chains of \(P\) \cite{greene}. We count vertices in a chain. The first part is the height, and the number of positive parts is the width by Dilworth's theorem. Liu and Weselcouch proved that \(K_P\) determines \(\sh(P)\) and isolated the family \((h,2,2,1^k)\) in their study of which shapes admit nonisomorphic orders with equal series \cite[Corollary 3.12 and Section 5]{lw}. Their collision construction in Theorem 5.5 covers shapes containing \((3,3,1)\) or \((2,2,2,2)\). The shapes here contain neither. The published connected seed supplies collisions at \(k=5\) after lifting the height \cite{seed}. The corresponding height-two uniqueness case is covered by the matching-three result \cite[Corollary 1.2 with \(r=3\)]{htwo}. Earlier computational candidate notes treated heights three through five \cite{hthree,hfour,hfive}.

\begin{theorem}\label{thm:cutoff}
For every integer \(k\geq0\), let \(P\) be a finite naturally labeled poset with Greene shape \((6,2,2,1^k)\). If \(0\leq k\leq4\) and \(Q\) is any finite naturally labeled poset with \(K_P=K_Q\), then \(P\) and \(Q\) are isomorphic as posets. For every \(k\geq5\) there exist two nonisomorphic finite naturally labeled posets of that shape with equal \(K\).
\end{theorem}

The new exclusion is at \(k=4\). Cutting out the uppermost maximum antichain leaves a core of only seven vertices. The crux is to characterize exactly which multisets of attachments restore that canonical antichain and the target shape. The resulting census gives one row per isomorphism class. We then use exact finite evaluations to compare rows globally, including rows from different cores. The positive witness and the two uses of isolate padding complete the theorem.

\section{The seven-point reduction}
Let \(P\) have the \(k=4\) shape. It has fourteen vertices and width seven. Order the maximum antichains by inclusion of their generated ideals. There is a unique largest one, denoted \(A\) \cite[Lemma 4.10]{lw}. To see this, fix a partition into seven chains. Every maximum antichain selects one vertex from each chain. Given two such antichains, take the larger of their two choices in each chain. These larger choices form an antichain. Indeed, if two of them satisfy \(x<y\), use the original antichain containing \(y\). Its choice on the chain of \(x\) is at most \(x\), so it lies below \(y\), a contradiction. Iterating gives a maximum antichain dominating all others. The generated ideal determines its maximal elements and hence the antichain.

The core \(C=P\setminus A\) has seven vertices and height five or six, since a longest chain of \(P\) meets \(A\) at most once. Every core vertex is comparable with some member of \(A\) by maximality. No core vertex can be below one member and above another, since \(A\) is an antichain. Mark a core vertex lower if it is below a member of \(A\), and upper otherwise. The lower vertices form an ideal in \(C\).

\begin{lemma}\label{lem:encoding}
Fix a seven-vertex core \(C\) of height five or six and an ideal \(L\) marking its lower vertices. For an attachment \(a\), choose incidences with \(C\), directed from lower vertices to \(a\) and from \(a\) to upper vertices. Require the relation on \(C\cup\{a\}\) with exactly those incidences to be transitive. Glue seven such attachments, allowing repetitions, with no relations between attachments. Then the result is a poset in which the attachments are the uppermost maximum antichain exactly when, for every antichain \(S\) in \(C\),
\[
 |S|+\#\{a:a\text{ is incomparable with all of }S\}
 \ \leq\
 \begin{cases}
 7,& S\subseteq L,\\
 6,& S\not\subseteq L.
 \end{cases}                                                     \tag{1}
\]
For the target shape, require that the assembled order has height exactly six and that no two disjoint chains contain nine vertices in total (necessarily lengths \(6+3\) or \(5+4\)). Up to isomorphism, the resulting orders are in bijection with the admissible attachment multisets modulo the automorphism groups of the marked cores, one representative core per marked-core isomorphism class.
\end{lemma}

\begin{proof}
The single-attachment test already includes transitivity through one attachment between two core vertices. A path from one attachment to a second would require an upper core vertex at or below a lower one. The ideal condition forbids this. Thus the single-attachment tests suffice for the glued relation, even for repeated types.

Every antichain of the assembled order consists of a core antichain \(S\) and some of the attachments incomparable with all of \(S\). Taking all such attachments gives the left side of (1). The bound seven gives width seven. With \(S=\{v\}\), a core vertex \(v\) incomparable with every attachment would give eight on the left of (1). Hence every core vertex meets an attachment and its mark is recoverable from the direction of incidence. The ideal generated by the attachments is exactly their union with \(L\). The bound six says that no maximum antichain uses a vertex outside that ideal. This is equivalent to the uppermost condition. Conversely the uppermost maximum antichain in a target order gives the same inequalities.

For height six and width seven on fourteen points, the six parts after the first sum to eight. The only possible tails are \((3,1^5)\) and \((2,2,1^4)\). The latter occurs exactly when two chains cover at most eight vertices. A union of at least nine can be made disjoint by assigning overlap to one chain, then shortened to two disjoint chains totaling nine. With both lengths at most six, the two options are \(6,3\) and \(5,4\).

Finally an isomorphism preserves the uppermost maximum antichain, the induced core and its recovered marks. It therefore acts on the multiset of attachment types by a marked-core isomorphism. Conversely, a marked-core isomorphism carrying one multiset to the other extends by matching the copies of each type. This gives both coverage and uniqueness of the orbit representation.
\end{proof}

\section{Exhaustive comparison at \texorpdfstring{\(k=4\)}{k=4}}
The marked-core inventory was generated by adjoining maximal elements and removing duplicates. A second route built each core from a longest chain of length five or six, using the lower and upper chain thresholds of the remaining vertices and testing the remaining relations. The routes checked the marked inventory and single-attachment legality. They keep only attachment types for which the core with that single attachment has height at most six. Any taller extension would remain too tall after gluing. The traversal checks height exactly six on the assembled order. They produced \(2{,}682\) viable marked cores with \(10{,}035{,}359{,}790\) raw attachment multisets before the order and orbit filters.

The primary traversal applies (1), tests height, checks the chain obstructions and keeps one multiset per orbit. The two-chain test can use the core alone to find the possible splits: nine vertices in two disjoint chains require all seven core points and one attachment per chain. The core splits are thus \(5,2\) and \(4,3\). A split gives an obstruction when a different compatible attachment extends each chain. Both attachments can have the same type if it occurs at least twice. The separate traversal constructs the fourteen-point order and checks the disjoint chain obstructions directly. It also checks the canonical rows and the classification by nontrivial ordinal sum, meaning an ordinal sum of two nonempty orders. This occurs exactly when some proper rank has a unique order ideal \cite[Section 2.5]{lw}. Both classes enter the full comparison. It therefore uses no uniqueness inference from the lower-height candidates.

For a finite palette \(w=(w_1,\dots,w_m)\) of positive integers, set \(E_w(P)=K_P(w_1,\dots,w_m,0,0,\ldots)\). Fixing a weak coloring of the core gives an interval of allowed colors at each attachment. With no relations among the attachments, the sums of allowed weights multiply, times the weight of the core coloring. Summing gives \(E_w(P)\). The separate evaluator works on the full relation: a weak coloring is a chain of ideals \(I_0=\varnothing\subseteq I_1\subseteq\cdots\subseteq I_m=P\), where \(I_j\) collects colors at most \(j\). A transition contributes \(w_j^{|I_j\setminus I_{j-1}|}\). For the palettes below even the unrestricted weight bound \((\sum_j w_j)^{14}\) is at most \(22^{14}<2^{64}\). All evaluations are exact.

The comparison assigns source identifiers to all rows. It sorts the evaluation keys globally in disk-backed runs and checks the run membership against source identifiers and keys. The sort groups by the full tuple of evaluations computed so far. Source identifiers track individual rows. After each pass it marks every row in each group of size at least two and checks membership by a separate scan. A refinement rechecks the chosen rows against the bitmap and their earlier keys, computes the next value by both algorithms, and compares the enlarged keys. Thus a cross-core tie cannot be dropped simply because its rows came from different shards.

\begin{center}
\begin{tabular}{lrrr}
\toprule
New palette & Rows compared & Tied pairs & Rows retained\\
\midrule
\((1,2,4)\) & \(855{,}582{,}262\) & \(127{,}373{,}356\) & \(204{,}367{,}006\)\\
\((2,3,5,7)\) & \(204{,}367{,}006\) & \(4{,}563\) & \(9{,}126\)\\
\((1,2,3,5,11)\) & \(9{,}126\) & \(0\) & \(0\)\\
\bottomrule
\end{tabular}
\end{center}
A group of size \(m\geq 2\) contributes \(m\) retained rows and \(\binom m2\) tied pairs. In the first pass, \(94{,}773{,}513\) groups contribute \(127{,}373{,}356\) pairs, including \(94{,}662{,}677\) cross-core pairs. In the second pass every tied group has size two. The input contains \(156{,}942{,}408\) nontrivial ordinal sums. Equal formal series would agree under every finite evaluation, so the empty final tie set gives the exclusion at \(k=4\).

\clearpage
\section{The witness and transfer to other sizes}
Table~\ref{tab:witness} gives the lower covers in a fifteen-point pair. These orders come from the published twelve-point seed \cite[Table 1]{seed} by adding a three-element chain below both orders. For one new minimum the transformation on series is
\[
 K_P\longmapsto\sum_{i\geq1} x_i K_P(x_i,x_{i+1},\ldots),
\]
since the color of that minimum is at most every original color. Three iterations preserve equality. A common lower chain of three increases the size of an optimal union of \(j\) chains by three for each \(j\geq1\): concatenate it to one of the chains for the lower bound, and remove it from any union for the upper bound. The seed shape \((3,2,2,1^5)\) therefore becomes \((6,2,2,1^5)\).

\begin{table}[htbp]
\centering\small
\begin{tabular}{c@{\qquad}ll}
\toprule
Vertex & Lower covers in \(P\) & Lower covers in \(Q\)\\
\midrule
1 & \(\varnothing\) & \(\varnothing\)\\
2 & \(1\) & \(1\)\\
3 & \(2\) & \(2\)\\
4,5 & \(3\) & \(3\)\\
6,7 & \(3\) & \(4\)\\
8,10 & \(4\) & \(4\)\\
9,11 & \(4\) & \(3\)\\
12 & \(3\) & \(3\)\\
13 & \(5,8,10,11,12\) & \(7,8,10,11,12\)\\
14 & \(6,7,10,11,12\) & \(5,6,10,11,12\)\\
15 & \(6,7,8,9\) & \(5,7,8,9\)\\
\bottomrule
\end{tabular}
\caption{The height-six pair at \(k=5\). In a grouped row, the indicated lower-cover set applies to each listed vertex.}
\label{tab:witness}
\end{table}

In \(P\) the unique vertex with three strict predecessors and one strict successor is \(5\), with successor \(13\) having nine strict predecessors. In \(Q\) it is \(9\), with successor \(15\) having eight. This distinguishes the orders. The computation also checks the shape, nonisomorphism and all \(16{,}384\) coefficients in each of the monomial and fundamental bases for the printed pair.

Disjoint union with an isolate multiplies \(K_P\) by \(K_{\{\bullet\}}\) and appends a singleton part to the Greene shape. For the shape statement, the chain-union maximum for a disjoint sum is the maximum over allocations of its chains to the components. The partial sums are therefore obtained by merging the nonincreasing Greene parts of the components. Common isolate padding preserves nonisomorphism because the same number of isolated components can be cancelled from both sides. A collision at \(k<4\) would thus yield one at \(k=4\), and the displayed pair yields a collision at each \(k>5\). Since equality of series determines the Greene shape, the exclusion applies to every naturally labeled comparison order in Theorem~\ref{thm:cutoff}.

\clearpage
\section{Scope, further extensions, and assurance}
\subsection{Scope and further directions}
The result concerns natural labelings and height six. The height-independent cutoff remains open. A separate candidate result shows that for \(k=4\), any collision at height greater than \(665\) can be shortened to one at height \(665\) \cite[Theorem 1.1 and Corollary 1.2]{hbound}.

\subsection{Research standard, status and verification}
The author uses his published research and verification protocol, the \emph{AI Assisted Mathematical Research Public Release Standard} (AIM-R), version 2.6, editorial edition 2 \cite{aimr}. Theorem~\ref{thm:cutoff} is a computational candidate. Its evidence is the written reduction and padding arguments, exhaustive exact finite comparison with separate implementation checks, and the explicit finite witness. The packaged full replay reproduced the exact comparison from a clean extraction. The original run and replay share the written marked-core reduction and computational kernels. The verification report and \texttt{ASSURANCE.md} map the claim to its evidence and limits.

\subsection{AI assistance and actual human assessment}
Robert Barritz directed the project and retains responsibility for release and corrections. Codex developed the mathematics and computation, checked the sources, and prepared the manuscript. Separate Codex sessions, Claude (Anthropic) and ChatGPT (OpenAI) provided adversarial AI review. The verification report identifies the editions reviewed and the scope of the census and comparison checks. No qualified human mathematical examination is documented.

\subsection{Tools and computational resources}
Python orchestrates the census and replay. Compiled C\# implements the main traversals, exact integer evaluation and disk-backed comparison. The computation relies on the implementations, compiler, runtime and operating-system storage. Reproduction uses local tools and needs no external AI service.

\subsection{Reproducibility and supporting material}
The support ZIP \texttt{Height\_six\_P\_partition\_cutoff\_V1\_support.zip} is archived with this paper at \url{https://doi.org/10.5281/zenodo.24203983}. It contains the source, claim map, receipts and reproducibility guide. Start with \texttt{README.md}. The \emph{Verification and Reproducibility Report} is at
\begin{center}
\small\path{report/Verification_and_reproducibility_report_V1.pdf}.
\end{center}
\subsection{Reuse and declarations}
Original material is offered under CC0 1.0 Universal. Cited works retain their applicable rights.

\subsection{Corrections}
Send error reports through \url{https://tally.so/r/XxVr7O} with the edition and affected statement. Released editions will be preserved and substantive corrections linked to the affected version.

\end{document}